\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={All-time linear magnetic amplification with slowly relaxing chirality},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\title{All-time linear magnetic amplification with slowly relaxing chirality}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In an exact real Beltrami sector of the Abelian Maxwell--anomaly system, we determine the all-time linear magnetic amplification when axial chirality relaxes slowly. The magnetic infinitesimal-seed response retains the displacement current and the actual zero initial electric field. A stable logarithmic-derivative equation controls the response through the instability crossing; a normalized post-crossing energy proves that its first subsequent maximum is the global absolute maximum. The scaled log peak equals the integrated instantaneous growing root with an $O(\Gamma)$ error as the chirality flip rate $\Gamma$ vanishes. At one parameter point an exact Bessel reduction gives the leading prefactor. The nonlinear energy bound distinguishes this derivative amplification from any finite-seed growth law.
\end{abstract}

\section{Exact model and infinitesimal seed}
The frozen-chirality chiral plasma instability and the damped time-dependent full Maxwell mode equation are established \cite{tuchin}. Nonlinear chiral helicity transfer and turbulence have also been studied in substantially richer settings \cite{mace,brandenburg}. Here we ask a different, precise mathematical question: in a single exact real mode with deterministically decaying axial chirality, what is the maximum linear magnetic amplitude over all time, with displacement current retained and without initializing in an instantaneous growing eigenstate?

Use a periodic domain admitting a fixed wave number $k>0$, and the real field
\[
 \mathbf b(z)=(\cos kz,-\sin kz,0).
\]
It satisfies $\nabla\cdot\mathbf b=0$, $\nabla\times\mathbf b=k\mathbf b$, and $|\mathbf b|^2=1$. Consider the Abelian Maxwell equations with current
\[
 \mathbf J=\sigma\mathbf E+c_A\mu\mathbf B,
 \qquad
 \partial_t n_5=c_A\mathbf E\cdot\mathbf B-\Gamma n_5,
 \qquad n_5=\chi\mu ,
\]
where $\sigma,c_A,\chi>0$ and the chirality relaxation rate $\Gamma>0$. Freeze a zero fluid velocity sector, $\mathbf B=B(t)\mathbf b$, $\mathbf E=E(t)\mathbf b$, spatially homogeneous $\mu(t)$. This sector is consistent with the stipulated anomaly and Maxwell equations: both divergence constraints hold with zero electric charge, the current is parallel to the magnetic field so its Lorentz force vanishes, and the scalar axial source is homogeneous. Constant pressure, vanishing flow, and a homogeneous vector chemical potential (e.g.\ zero) give no convection, diffusion, or CSE divergence. Faraday and Amp\`ere, including the displacement current, yield the exact scalar system
\begin{equation}\label{nonlin}
 B'=-kE,\qquad
 E'=(k-c_A\mu)B-\sigma E,\qquad
 \mu'=\frac{c_A}{\chi}EB-\Gamma\mu.
\end{equation}
The initial data are
\[
 B(0)=\varepsilon,\qquad E(0)=0,\qquad
 \mu(0)=\mu_0>k/c_A.
\]
All parameters except $\Gamma$ and the initial seed $\varepsilon$ are fixed and strictly positive.

There are two exact checks of the signs in \eqref{nonlin}:
\begin{align}
 \left(\chi\mu+\frac{c_A}{2k}B^2\right)'&=-\Gamma\chi\mu,\label{hel}\\
 \left(\frac{B^2+E^2+\chi\mu^2}{2}\right)'&=-\sigma E^2-\Gamma\chi\mu^2.\label{energy}
\end{align}
The first is the helicity balance in the normalized Beltrami sector. The second supplies a coercive bound, so the finite-dimensional nonlinear flow is global for these initial data.

At $\varepsilon=0$, the exact background is $B=E=0$, $\mu=\mu_0 e^{-\Gamma t}$. The smooth ODE flow is differentiable in $\varepsilon$ on every fixed finite time interval. Since the first variation of $EB$ at this background vanishes, the axial variation is zero. The magnetic derivative $b_\Gamma=\partial_\varepsilon B|_{\varepsilon=0}$ therefore satisfies
\begin{equation}\label{lin}
 b_\Gamma''+\sigma b_\Gamma'
 +(k^2-kc_A\mu_0e^{-\Gamma t})b_\Gamma=0,\qquad
 b_\Gamma(0)=1,\quad b_\Gamma'(0)=0.
\end{equation}
The latter condition is imposed by the actual zero initial electric field. The all-time maximum below concerns this linear solution.

\section{The sharp slow-relaxation peak}
Set
\[
 s_*=\log(c_A\mu_0/k)>0,\quad t_c=s_*/\Gamma,\quad
 a(s)=k(c_A\mu_0e^{-s}-k),
\]
and for $0\leq s\leq s_*$ let
\[
 \lambda(s)=\frac{\sqrt{\sigma^2+4a(s)}-\sigma}{2},
 \qquad \mathcal A=\int_0^{s_*}\lambda(s)\,ds.
\]
Thus $\lambda$ is the positive frozen root before the crossing, and $\mathcal A>0$.

\begin{theorem}\label{thm}
For every $\Gamma>0$, the all-time absolute maximum of $b_\Gamma$ is attained at its first stationary point after $t_c$. As $\Gamma\downarrow0$,
\begin{equation}\label{main}
 \Gamma\log\max_{t\geq0}|b_\Gamma(t)|
 =\mathcal A+O(\Gamma).
\end{equation}
The peak is $b_\Gamma(t_c)(1+O(\Gamma))$. The constants depend only on the fixed model parameters.
\end{theorem}
\subsection{Tracking through the crossing}
Write $b=b_\Gamma$, $v=b'$. On $[0,t_c]$ we have
\[
 b'=v,\qquad v'=a(\Gamma t)b-\sigma v,\qquad b(0)=1,\quad v(0)=0.
\]
This system is cooperative; the nonnegative quadrant is invariant. In particular $b\geq1$ and $v\geq0$, and
\[
 v(t)=\int_0^t e^{-\sigma(t-u)}a(\Gamma u)b(u)\,du>0
 \quad (0<t\leq t_c),
\]
since $a$ is strictly positive before $t_c$. The logarithmic derivative $z=v/b\geq0$ obeys the exact Riccati equation
\begin{equation}\label{ric}
 z'=a(\Gamma t)-\sigma z-z^2 .
\end{equation}
The positive root satisfies $\lambda^2+\sigma\lambda=a$, $\lambda(s_*)=0$, and
\[
 \lambda_s=-\frac{kc_A\mu_0 e^{-s}}{\sqrt{\sigma^2+4a(s)}}.
\]
Since $\sigma>0$, $L=\sup_{[0,s_*]}|\lambda_s|$ is finite, including at the crossing. Subtracting the exact equation for the error $e=z-\lambda(\Gamma t)$ gives
\[
 e'=-(\sigma+z+\lambda)e-\Gamma\lambda_s(\Gamma t),
 \qquad e(0)=-\lambda(0).
\]
As $z,\lambda\geq0$, the integrating factor yields
\begin{equation}\label{err}
 |e(t)|\leq \lambda(0)e^{-\sigma t}+\Gamma L/\sigma .
\end{equation}
This explicitly accounts for the nonzero initial mismatch. Integrating up to $t_c$,
\begin{equation}\label{action}
 \left|\log b(t_c)-\frac{\mathcal A}{\Gamma}\right|
 \leq \frac{\lambda(0)+Ls_*}{\sigma}=:C .
\end{equation}
Moreover
\begin{equation}\label{cross}
 0<z(t_c)\leq\lambda(0)e^{-\sigma s_*/\Gamma}+\Gamma L/\sigma
 =O(\Gamma).
\end{equation}
Thus the instantaneous growing root controls the accumulated logarithmic amplification up to a bounded error, despite the crossing and the true initial derivative.

\subsection{The first peak controls the entire tail}
For $t\geq t_c$, put
\[
 q(t)=k^2-kc_A\mu_0e^{-\Gamma t}.
\]
It is zero at $t_c$, strictly positive after it, and increasing. The velocity now satisfies $v'=-\sigma v-q b$. While $v\geq0$, one has $b\geq b(t_c)>0$ and $v'\leq-\sigma v$. Since $v(t_c)>0$, its first subsequent zero $t_p$, if finite, is strictly after $t_c$. It must be finite: otherwise for all $t\geq t_c+1$ one would have $v'\leq-q(t_c+1)b(t_c)<0$, a contradiction to $v\geq0$ indefinitely. Integrating the bound $v(t)\leq v(t_c)e^{-\sigma(t-t_c)}$ until $t_p$ gives
\[
 b(t_c)\leq b(t_p)\leq b(t_c)+v(t_c)/\sigma
 =b(t_c)\bigl(1+z(t_c)/\sigma\bigr).
\]

The absolute amplitude after this first peak requires a separate estimate, since $b$ can later change sign. On $[t_p,\infty)$ define the positive normalized energy
\[
 J(t)=b(t)^2+\frac{v(t)^2}{q(t)} .
\]
By direct differentiation,
\begin{equation}\label{normalized}
 J'(t)=-\left(\frac{2\sigma}{q(t)}+\frac{q'(t)}{q(t)^2}\right)v(t)^2\leq0 .
\end{equation}
At $t_p$, $J(t_p)=b(t_p)^2$, so every later absolute amplitude is no larger than $b(t_p)$. Before $t_p$, the positive field was increasing. Hence $b(t_p)$ is the global absolute maximum. The singular normalized energy at $q=0$ is never used at $t_c$.

Combining \eqref{cross} and \eqref{action} proves Theorem \ref{thm}. In particular an explicit upper error in the scaled log peak is $\Gamma C+\Gamma\log(1+(\lambda(0)e^{-\sigma s_*/\Gamma}+\Gamma L/\sigma)/\sigma)$, and the lower error is $-\Gamma C$. This controls all times, not just a fixed observation window or the pre-crossing evolution.

\section{An exact Bessel check and prefactor}
At the special point $k=1,\sigma=2,c_A\mu_0=4$, the positive root and action are
\[
 s_*=\log4,\quad \lambda(s)=2e^{-s/2}-1,\quad
 \mathcal A=2-\log4 .
\]
A separate special-function argument verifies the action and gives the exact multiplicative leading factor. Set $b=e^{-t}w(X)$,
\[
 X(t)=\frac4\Gamma e^{-\Gamma t/2},\quad
 X_0=\frac4\Gamma,\quad X_c=\frac2\Gamma .
\]
Direct substitution into \eqref{lin} gives $X^2 w_{XX}+Xw_X-X^2w=0$. The true initial conditions are $w(X_0)=1$ and $w_X(X_0)=-1/2$. Using the standard modified Bessel functions,
\[
 w(X)=A_I I_0(X)+A_K K_0(X),\quad
 \begin{cases}
 A_I=X_0(K_1(X_0)-K_0(X_0)/2),\\
 A_K=X_0(I_1(X_0)+I_0(X_0)/2).
 \end{cases}
\]
These coefficients follow directly from $I_0'=I_1$, $K_0'=-K_1$ and the Wronskian $I_0K_1+I_1K_0=1/X_0$.

For fixed $\nu=0,1$, the positive-real integral representations give
\[
 I_\nu(x)=\pi^{-1}\int_0^\pi e^{x\cos\theta}\cos(\nu\theta)\,d\theta,\qquad
 K_\nu(x)=\int_0^\infty e^{-x\cosh u}\cosh(\nu u)\,du .
\]
Scale the integration variables by $x^{-1/2}$. In the $I_\nu$ representation extract $e^x$, then $1-\cos\theta\geq2\theta^2/\pi^2$ on $[0,\pi]$ supplies the integrable Gaussian bound after rescaling. The scaled integrand tends to $e^{-v^2/2}$. In the $K_\nu$ representation extract $e^{-x}$; $\cosh u-1\geq u^2/2$ and $\cosh(\nu v/\sqrt{x})\leq e^v$ for $x\geq1$ give the integrable bound $e^{-v^2/2+v}$. Dominated convergence and the elementary Gaussian integral prove
\[
 I_\nu(x)\sim\frac{e^x}{\sqrt{2\pi x}},\qquad
 K_\nu(x)\sim\sqrt{\frac{\pi}{2x}}e^{-x}.
\]
At the crossing the $I$ branch is smaller than the $K$ branch by relative order $e^{-4/\Gamma}$, since $X_0-X_c=2/\Gamma$. The dominant branch gives
\[
 b(t_c)\sim\frac34\sqrt{\frac{X_0}{X_c}}e^{X_0-X_c-t_c}
 =\frac{3\sqrt2}{4}e^{(2-\log4)/\Gamma}.
\]
By the peak/crossing ratio already established, this proves the stronger special-point formula
\begin{equation}
 \boxed{\lim_{\Gamma\downarrow0}
 e^{-(2-\log4)/\Gamma}\max_{t\geq0}|b_\Gamma(t)|
 =\frac{3\sqrt2}{4}.}
\end{equation}
The action at this point has therefore also been obtained by an exact transform and real-axis integral asymptotics, not by the tracking estimate.

\section{Scope and nonlinear limitation}
The exact nonlinear energy \eqref{energy} yields
\[
 |B_\varepsilon(t)|^2\leq\varepsilon^2+\chi\mu_0^2
\]
uniformly in $t$ and $\Gamma$. Consequently the exponentially large derivative of the magnetic field is not an exponentially large field at fixed positive seed. We have not interchanged the seed derivative, the slow-relaxation limit and the all-time supremum. With displacement current retained, even the instantaneous helicity derivative vanishes at the stipulated initial $E=0$ state despite the axial value exceeding the frozen instability threshold. Frozen growth is not a general nonlinear helicity-production or branching-ratio theorem.

The accompanying exact symbolic and rational checks verify the reduction, energy and helicity identities, Riccati equation and normalized energy, Bessel transformation and Wronskian coefficients, and the special-point action and algebraic prefactor. They check the theoretical action enclosure, not a numerically computed trajectory. The proof above, not a numerical scan, supplies the global peak.

The time-dependent damped chiral mode equation is already present in \cite{tuchin}. Our result concerns the deterministic exponentially relaxing axial reservoir and actual all-time derivative peak with controlled scaled-action error. It neither replaces the interacting chiral-instability dynamics of \cite{mace,brandenburg}, nor provides a nonlinear helicity conversion efficiency, inverse cascade, detector signal-to-noise or heavy-ion prediction. There is no claim concerning a physical apparatus or exhaustive novelty.

\paragraph{AI assistance and reproducibility.} ChatGPT extensively assisted mathematical research, analysis, checking and manuscript preparation under the author's direction. The proofs are analytical; the standalone checks supplement rather than replace them.

\end{document}